\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\Sp}{\operatorname{Sp}}
\newcommand{\tf}{\operatorname{tf}}
\title{Exact geodesic scattering at finitely many amplitudes of vacuum plane waves}
\author{RequireBuzz}
\date{}
\begin{document}
\maketitle
\begin{abstract}
One smooth vacuum plane-wave profile on any prescribed time interval can realize arbitrary independent symplectic geodesic transfer matrices at finitely many distinct positive amplitudes, with arbitrary prescribed finitely many time moments. For harmonic polynomial pp-wave profiles, the same simultaneous control holds for arbitrary finite symplectic jets in the initial phase variables and for all the coefficient moments. The linear construction also works with diagonal profiles and with constant-strength pulses in equal cells of prescribed duty fraction.
\end{abstract}
\section{Statements and geometry}
Write $\mathcal S_0$ for the real symmetric trace-free $d\times d$ matrices, $d\ge2$. Fix $T>0$, distinct positive $a_1,\ldots,a_m$ and $q\ge0$.
\begin{theorem}\label{lin}
For arbitrary $S_i\in\Sp(2d,\mathbb R)$ and $M_k\in\mathcal S_0$ ($0\le k\le q$), there is $H\in C_c^\infty((0,T),\mathcal S_0)$ such that $x''=a_iH(t)x$ has transfer matrix $S_i$ from $0$ to $T$, and $\int_0^Tt^kH(t)\,dt=M_k$.
\end{theorem}
\begin{theorem}\label{jet}
Fix $r\ge1$ and write $\mathcal H_\ell$ for the harmonic homogeneous polynomials of degree $\ell$ on $\mathbb R^d$. At each $a_i$ prescribe an arbitrary $r$-jet of an origin-fixing local symplectic diffeomorphism of $\mathbb R^{2d}$. A single potential
\[
 U=\sum_{\ell=2}^{r+1}U_\ell,\qquad
 U_\ell\in C_c^\infty((0,T),\mathcal H_\ell)
\]
realizes these jets as the time-$T$ maps of $x''=a_i\nabla_xU(t,x)$ and simultaneously realizes arbitrary prescribed $\int_0^Tt^k U_\ell(t,\cdot)\,dt\in\mathcal H_\ell$, for every $0\le k\le q$ and $2\le\ell\le r+1$.
\end{theorem}
For $g_a=2\,dt\,dv+|dx|^2+2aU\,dt^2$, the only potentially nonzero Christoffel symbols, up to symmetry in lower indices, are $\Gamma^i_{tt}=-a\partial_iU$, $\Gamma^v_{tt}=a\partial_tU$, $\Gamma^v_{ti}=a\partial_iU$. The only possible Ricci component is $\mathrm{Ric}_{tt}=-a\Delta_xU$, so harmonicity makes the metric Ricci flat. In Theorem~\ref{lin}, $U=x^\top Hx/2$. Taking $t$ affine gives the stated transverse equation; the null condition determines $v'$. If incoming and outgoing free rays are compared by extrapolation to $t=0$, the scattering matrix is $D(-T)S_i$, where $D(s)=\left(\begin{smallmatrix}I&sI\\0&I\end{smallmatrix}\right)$. This fixed change preserves both conclusions, using postcomposition of jets in Theorem~\ref{jet}. The amplitudes label distinct metrics from the same profile, not distinct energies in one metric. The jet statement concerns a common neighborhood of the central ray, not global completeness.

\section{A regular auxiliary endpoint}
Let $G=\Sp(2d,\mathbb R)^m$. For piecewise constant $F\in\mathcal S_0$ and $\rho>0$, consider
\[
 X_i'=L_iX_i,\quad L_i=\begin{pmatrix}0&I\\K_i&0\end{pmatrix},
 \qquad K_i=a_iF-a_i^2\rho I<0,\qquad X_i(0)=I.
\]
\begin{lemma}
There is a two-interval auxiliary trajectory at which the derivative of the combined endpoint and $F$-moment map is onto, allowing finite piecewise constant refinements of the variations.
\end{lemma}
\begin{proof}
Use $F=\varepsilon\operatorname{diag}(b_r)$ on both intervals with distinct $b_r$ of sum zero, and two different positive constants $\rho$. For sufficiently small $\varepsilon>0$, in each interval the $2\omega_{ir}$ are all distinct, and for each fixed $r\ne s$ the sums and absolute differences of $\omega_{ir},\omega_{is}$ over $i$ are nonzero and distinct, where $\omega_{ir}=(a_i^2\rho-a_i\varepsilon b_r)^{1/2}$. The separation uses the leading terms $2a_i\sqrt\rho$ and the first-order splitting within each $i$. For the absolute differences order $b_r>b_s$; their expansion is
\[
 \omega_{is}-\omega_{ir}=
 \frac{\varepsilon(b_r-b_s)}{2\sqrt\rho}
 +\frac{\varepsilon^2(b_r^2-b_s^2)}{8a_i\rho^{3/2}}
 +\frac{\varepsilon^3(b_r^3-b_s^3)}{16a_i^2\rho^{5/2}}
 +O(\varepsilon^4).
\]
If the quadratic term vanishes, the cubic coefficient separates them.

An annihilator of the derivative is represented by $Z_i\in\mathfrak{sp}(2d)$ under the nondegenerate trace pairing and a polynomial $P(t)$ in $\mathcal S_0$ of degree at most $q$. Put
\[
 Y_i=X_i Z_i X_i^{-1}=\begin{pmatrix}A_i&B_i\\C_i&-A_i^\top\end{pmatrix}.
\]
From $X_i(T)^{-1}\delta X_i(T)=\int X_i^{-1}\delta L_i X_i\,dt$, testing scalar and trace-free variations on subintervals gives pointwise
\[
 \sum_i a_i^2\operatorname{tr} B_i=0,\qquad
 \tf\Big(\sum_i a_i B_i\Big)+P(t)=0.
\]
On each interval the coordinate flows are
$\left(\begin{smallmatrix}\cos\omega u&\sin(\omega u)/\omega\\
-\omega\sin(\omega u)&\cos\omega u\end{smallmatrix}\right)$.
Thus each diagonal entry of $B_i$ has only a constant and frequency $2\omega_{ir}$, and each off-diagonal entry has only the corresponding nonzero sum and difference frequencies. The first identity forces diagonals constant; the second forces off-diagonals zero. Here polynomials and distinct nonzero complex exponentials are independent (differentiate past the polynomial degree and apply the Vandermonde determinant).

The commutator $Y'=[L,Y]$ gives $A'=C-BK$, $B'=-A^\top-A$, $C'=KA+A^\top K$. Hence $A$ is skew and $A'$ is symmetric, so $A'=0$ and $C=BK$; the simple spectrum of $K$ then gives $A=0$. Across the switch $B,C$ are continuous and $K$ changes by a nonzero scalar matrix, forcing $B=0$. All $Z_i$ and then $P$ vanish. The image is finite dimensional, so a finite collection of variations and a common refinement suffice.
\end{proof}
\section{An identity loop regular with zero moments}
The unrestricted-time auxiliary endpoints form a semigroup $\mathcal R$. Each constant control flows on a conjugate of a product of rotation tori, so recurrence approximates its inverse at positive times. Consequently $\overline{\mathcal R}$ is a subgroup. It contains an open set $O\subset\mathcal R$ by the lemma, so it is all of the connected group $G$. For any $g$, the open set $gO^{-1}$ meets $\mathcal R$ and gives $g\in\mathcal R$. Append a realization of the inverse of the lemma's endpoint: varying just the first portion preserves combined regularity.

Write $L$ for the duration and $R_0,\ldots,R_{h-1}$ for the signed permutation matrices. Their conjugation average on $\mathcal S_0$ is zero: the sign average deletes off-diagonals and the permutation average makes diagonals scalar. In $h^{q+1}$ consecutive slots of length $L$, put the loop with $F$ conjugated by $R_{\ell(n)}$, where $\ell(n)$ is the base-$h$ digit sum of $n$ modulo $h$. Keep $\rho$ unchanged. Each slot is an identity loop. For any nontrivial $h$th root $\zeta$,
\[
 \sum_{n=0}^{h^{q+1}-1}\zeta^{\ell(n)}e^{nz}
 =\prod_{j=0}^{q}\sum_{b=0}^{h-1}\zeta^b e^{bh^jz}
\]
vanishes to order at least $q+1$ at zero. Finite Fourier inversion makes the sums of $n^k$ equal across slots of each label for $k\le q$. Expand $(nL+t)^k$ to see all moments vanish. Regularity remains by varying the first slot only. Rescale to unit time; both controls scale by the square of the old duration under the time change, endpoints undergo fixed conjugation, and moments scale by nonzero factors.

\section{Smooth vacuum realization}
Select a finite affine parameter family $(F_p,\rho_p)$ in the loop, with equal fixed subdivisions and invertible combined derivative. Shrink its closed parameter ball so that $\rho_p$ stays uniformly positive. Choose a periodic diagonal $Q\in\mathcal S_0$ with averages $\langle Q\rangle=0$, $\langle Q^2\rangle=I$. Explicitly take
\[
 Q(s)=\sqrt{\frac{2d}{d-1}}\sum_{\ell=1}^{d-1}
      \operatorname{diag}(w_\ell)\sin(2\pi\ell s),
\]
where the $w_\ell$ are an orthonormal basis of the sum-zero hyperplane; its projection has diagonal $(d-1)/d$. Choose smooth $0\le\chi_n\le1$, vanishing near endpoints and subdivision points, with the total length where it differs from one tending to zero. Set
\[
 P_{n,p}=\chi_n\sqrt{\rho_p}Q(nt),\qquad
 H_{n,p}=\chi_n F_p+(P_{n,p})'.
\]
This is smooth, compactly supported and trace free. In $(x,y)$ coordinates with $y=x'-aP_{n,p}x$, the coefficient is
\[
 \begin{pmatrix} aP_{n,p}&I\\ a\chi_nF_p-a^2P_{n,p}^2&-aP_{n,p}\end{pmatrix}.
\]
There is no endpoint coordinate change. The coefficients are uniformly bounded; the primitives of their differences from the auxiliary coefficients tend uniformly to zero, including first parameter derivatives. Indeed the cutoff region has vanishing length, while bounded periodic primitives for $Q,Q^2-I$ give $O(n^{-1})$ on each fixed constant interval before cutoff. If $E_n(t)=\int_0^t(A_n-A)$, the variation formula
\[
 X_n-X=\int_0^t A_n(X_n-X)+E_n(t)X(t)-\int_0^t E_n X'
\]
and Gronwall give uniform convergence. Applying the same argument to the stacked system of $X$ and its parameter derivatives gives $C^1$ convergence of endpoints. The $k=0$ moment of $P'$ vanishes; for positive $k$ integration by parts gives $-k\int_0^1t^{k-1}P(t)\,dt\to0$, also with derivatives by the same primitive bound. Thus the moment map converges in $C^1$ as well.

Use target coordinates centered at $(I_G,0)$ and normalize the auxiliary derivative to the identity. On a sufficiently small closed ball of radius $r_0$, the actual maps $f_n$ obey $\|Df_n-I\|\le1/2$ and $|f_n(0)|<r_0/4$ for large $n$. For $|z|<r_0/4$, the map $p\mapsto p-f_n(p)+z$ contracts that ball into itself. Every such data point is realized exactly at a finite frequency, and its witness has invertible combined derivative.

\section{Arbitrary duration and moments}
Let $V$ be a symmetric identity neighborhood realizable in unit time with zero moments. Compression to $\delta$ uses $\delta^{-2}H(t/\delta)$ and conjugates the endpoint by $C_\delta=\operatorname{diag}(I,\delta^{-1}I)$. Translation and compression preserve zero moments. For the maximum Euclidean operator norm on the factors of $G$, the $V$-word length is $O_V(1+\log\|g\|)$. In the polar decomposition $g=KP$, the positive symplectic $P$ has symplectic real powers and $\|\log P\|=\log\|g\|$ by reciprocal eigenvalue pairs. Thus $P$ is a product of the claimed number of small equal powers. The compact connected orthogonal symplectic subgroup has bounded $V$-word length. This polar decomposition also proves connectedness of $G$.

Divide $T$ into $N$ equal windows, $\delta=T/N$. For a fixed target $S$, the norm of $C_\delta^{-1}S C_\delta$ is $O_{S,T}(N)$, so its word fits into $N$ windows for large $N$, padded with identities. Compress the factors and arrange them in chronological multiplication order. For nonzero moments, reserve disjoint small windows $[s_j,s_j+\delta]$ for distinct $s_j$ in $(0,T)$, $0\le j\le q$. Solve $\sum_j s_j^k D_j=M_k$. In the $j$th window compress an identity witness with unit-time moments $(\delta D_j,0,\ldots,0)$, possible for small $\delta$; the $k$th absolute-time moment is then exactly $s_j^kD_j$. On complementary windows use zero-moment controls, one realizing $S$, the others identities. The finite concatenation is smooth because every witness vanishes near its endpoints. This proves Theorem~\ref{lin}.

\section{Finite jets and their moments}
Let $\mathcal P_\ell$ be the degree-$\ell$ homogeneous polynomials on phase space, and $\pi(x,p)=x$. For $\ell\ge3$ the vectors
\[
 \left((-a_i P\circ\pi\circ g_i)_i,\ (t^kP)_{k=0}^q\right),
 \qquad P\in\mathcal H_\ell,\quad g\in G,\quad 0<t<T,
\]
span $\mathcal P_\ell^m\oplus\mathcal H_\ell^{q+1}$. To isolate component $i$ choose $P=\operatorname{Re}(x_1+\mathrm{i}x_2)^\ell$, hold $t$ and other $g_j$ fixed and compare $g_i=D_R h$ and $g_i=h$, where $D_R$ stretches $x_1$ by $R$ and its conjugate momentum by $R^{-1}$. Divide the difference by $R^\ell$ and take the limit in the finite-dimensional span. This obtains only component $i$, proportional to $(x_1\circ h)^\ell$. Every nonzero linear form is $x_1\circ h$ for a suitable $h$, and powers span by polarization. The remaining moment space is spanned by Vandermonde interpolation in $t$ with arbitrary $P$.

Pick finite bases as above across all $\ell$, perturbing the times slightly so they are distinct. Apply Theorem~\ref{lin} on the successive windows to obtain linear trajectories $G_i(t)$ hitting the chosen $g_i$ at those times and the desired linear endpoints. Assign the quadratic moments on the first window only (the conversion between local and absolute time moments is triangular invertible). In the interaction coordinates $w=G_i(t)^{-1}(x,p)$, the additional Hamiltonian is $-a_i\sum_{\ell\ge3}U_\ell(t,\pi G_i(t)w)$. Adding $U_\ell$ changes the degree $\ell-1$ of the endpoint by the Hamiltonian vector field of
\[
 -a_i\int_0^T U_\ell(t,\pi G_i(t)w)\,dt.
\]
Indeed the trajectory is $w(0)+O(|w(0)|^2)$, and substituting this error into a homogeneous field of degree $\ell-1$ raises the order; effects of this new term inside already present nonlinear fields also raise the order. Lower degrees are unchanged. The first difference between two symplectic endpoint jets agreeing in lower degrees is Hamiltonian: remove the common linear map and compose with an inverse, read symplecticity at the first nonzero degree to obtain $d(\iota_V\omega)=0$, and integrate radially to obtain a homogeneous primitive.

Replace each basis vector by an integral-one smooth bump near its chosen time times the corresponding $P$. The columns for the endpoint correction and the moment data approach the basis just constructed, so a sufficiently narrow finite selection gives an invertible matrix. Solve it for the exact corrections, then proceed through $\ell=r+1$. Local ODE dependence at the stationary origin ensures existence to $T$ on a neighborhood common to all finitely many systems. This proves Theorem~\ref{jet}.

\section{Consequences and boundaries}
\subsection*{First variation and focusing.}
Writing $X_a(T)$ for linear transfer, differentiation under the integral gives
\[
 \left.\frac{d}{da}\right|_{0}D(-T)X_a(T)
 =\int_0^T\begin{pmatrix}-tH&-t^2H\\H&tH\end{pmatrix}dt .
\]
Thus no linearized scattering need remain while finite-amplitude scattering is arbitrary; for example at amplitudes 1 and 2 respectively it can be $I$ and $-I$. For nonzero $a$ and a nontrivial profile, if the parallel bundle $A''=aHA$, $A(0)=I$, $A'(0)=0$ returns with $A'(T)=0$, then $A$ must become singular somewhere. Otherwise $B=A'A^{-1}$ is symmetric by the Wronskian and $(\operatorname{tr}B)'=-\operatorname{tr}(B^2)$, so its zero end values would imply $B=0$ and $H=0$.

\subsection*{Diagonal profiles and equal cells.}
For diagonal $H,M_k$ the theorem holds with group $(\Sp(2,\mathbb R)^d)^m$. In the lemma all blocks are diagonal, so scalar variation already kills every nonconstant diagonal frequency, and the scalar jump again kills the annihilator. All subsequent steps preserve diagonality; the positive polar factors and compact subgroups may be taken coordinatewise.

In either version, there are also piecewise constant solutions on equal time cells with any fixed duty fraction $0<\theta<1$: in each cell the profile is constant on the central fraction $\theta$ and zero off it. Zero-strength cells are allowed. To prove this, the zero- and nonzero-moment constructions leave a regular local parameter family in any one of their constituent witnesses. Changes on that window have invertible derivative onto global data because time reparameterization acts invertibly on moments and the preceding and following controls multiply the endpoints invertibly. Approximate this smooth family on $N$ equal cells using the cell average divided by $\theta$ in the central fraction. The primitives of coefficient differences, including first parameter derivatives, are $O(N^{-1})$ because each cell integral agrees and the families are uniformly bounded. Integration by parts for moments and the stacked ODE estimate give $C^1$ convergence, and the same contraction argument achieves the data exactly for every sufficiently large $N$. For $d=2$ the diagonal forces have opposite signs on the two coordinates, so this includes the mathematical transfer model of equal-spacing thick quadrupoles. There are no strength bounds, minimum cell counts, or fringe-field claims.

\subsection*{Amplitude limitations.}
At zero amplitude the map is fixed. For $d=2$, rotation by a right angle sends every trace-free symmetric $H$ to $-H$, so transfers at $a$ and $-a$ are constrained by conjugacy. For fixed $H$, the linear transfer is entire in complex $a$ by the Volterra series, preventing independent prescriptions at amplitudes with a finite accumulation point. The amplitude derivative, trivialized at its endpoint, is generated by the quadratic form proportional to $\int x^\top Hx\,dt$ along the unperturbed solution at amplitude $a$; multiplication by $a$ gives $[x^\top x']_0^T-\int|x'|^2dt$. Thus the phase-space jets here must not be confused with arbitrary amplitude derivatives. No lift to a universal cover, focal count, or transverse decay condition is imposed.

\section{Relation to earlier work}
Harte, Mieling, Oancea and Steininger \cite{harte}, Sections II.3--4, describe sandwich-wave memory and its leading moments; our question is exact simultaneous inverse realization. Balandin and Orlov \cite{balandin} solve the uncoupled thin-lens representation problem; the equal-cell result above uses thick cells and also prescribes moments and multiple amplitudes. Lazrag, Rifford and Ruggiero \cite{lazrag} prove a local Riemannian Franks lemma; Carballo and Miranda \cite{carballo}, Theorem 2 and Proposition 6, prove a Tonelli closed-orbit jet perturbation result. Neither result is used in this proof. \par\smallskip OpenAI's \emph{Vacuum gravitational collapse III} (December 30, 2026) suggested the effective focusing term and \emph{Robust blowup in unforced 3D Navier--\allowbreak Stokes V} (December 28, 2026) suggested control across finitely many parameter values; none of their theorems is assumed.

\noindent AI tools used: ChatGPT
\end{document}